\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathpazo}
\usepackage{microtype,booktabs}
\usepackage[a4paper,hmargin=28mm,top=27mm,bottom=26mm,headsep=14pt,headheight=14pt]{geometry}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={A triangle inequality and sharp bounds for the beta median},
 pdfauthor={See Hai Ong},pdfsubject={Probability inequalities and the incomplete beta function}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\numberwithin{equation}{section}
\DeclareMathOperator{\logit}{logit}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\sech}{sech}
\DeclareMathOperator{\atanh}{arctanh}
\DeclareMathOperator{\Beta}{Beta}
\newcommand{\E}{\mathbb E}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\Med}{\nu_{\mathrm B}}
\newcommand{\WH}{\nu_{\mathrm B2}}
\newcommand{\edge}{\nu_{\mathrm B4}}
\newcommand{\Linf}{\Lambda_\infty}
\newcommand{\ga}{\nu_\Gamma}

\newcommand{\eqn}[1]{\begin{equation}#1\end{equation}}
\allowdisplaybreaks[1]
\title[Sharp bounds for the beta median]{A triangle inequality and sharp bounds\\ for the beta median}
\author{See Hai Ong}
\email{seehai@u.nus.edu}
\date{19 December 2026}
\begin{document}
\begin{abstract}
Let $L(a,b)$ be the log odds of the median of the beta distribution with shapes $a,b>0$. We prove that $L_{ab}(a,b)>0$ for $a<b$. This yields a strict triangle inequality for median odds and determines the sign of the error of the ratio approximation that is exact when either shape is one. For $a>1/9$ the Wilson--Hilferty upper bound holds for every $b>a$ precisely when $a\ge\tau$, where $\tau\simeq0.616129$. We also give a uniform two-sided bound for the remainder in the second-order expansion of $L$. The optimal upper constant, approximately $0.01370871$, is approached only as both shapes tend to a common value near $0.962888$. These results resolve three conjectures of R.~F.~Lyon in \cite{Lyon}.
\end{abstract}
\maketitle

\section{Introduction and main results}\label{sec:intro}
For $a,b>0$, write $\Med(a,b)$ for the unique $p\in(0,1)$ satisfying
\[
 \int_0^p x^{a-1}(1-x)^{b-1}\dd x=\tfrac12\mathrm B(a,b).
\]
Many useful approximations to this median take the form $g(a)/(g(a)+g(b))$. For example, Kerman~\cite{Kerman} used $g(s)=s-1/3$ for shapes larger than one. In odds, every such approximation with $g>0$ satisfies the multiplicative identity
\[
 \frac{g(x)}{g(z)}=\frac{g(x)}{g(y)}\frac{g(y)}{g(z)}.
\]
What replaces this identity for the median itself?

Write
\[
 m(a,b)=\frac{\Med(a,b)}{1-\Med(a,b)},\qquad
 L(a,b)=\log m(a,b).
\]
Lyon~\cite[Lemma~6 and the discussion following it]{Lyon} proposed that the left side of the identity should be strictly smaller than the right for the true odds whenever $x<y<z$. He also suggested a sufficient monotonicity property. Our first result gives a local form of this property.

\begin{theorem}\label{thm:mixed}
For $0<a<b$ one has $L_{ab}(a,b)>0$. In particular, if $0<x<y$, then
$z\mapsto m(y,z)/m(x,z)$ is strictly increasing for $z\ge y$, and
\begin{equation}\label{eq:triangle}
 m(x,z)<m(x,y)m(y,z)\qquad(0<x<y<z).
\end{equation}
\end{theorem}

Lyon's Conjecture~3 concerns the ratio obtained by requiring equality with the median when either shape is one. Since $\Med(a,1)=2^{-1/a}$, this requirement determines $g$ up to a positive factor.

\begin{corollary}[Lyon's Conjecture 3]\label{thm:edge}
For $a,b>0$ let $\edge(a,b)=(2^{1/b}-1)/(2^{1/a}+2^{1/b}-2)$. Then
\[
 \sgn\bigl(\edge(a,b)-\Med(a,b)\bigr)
 =\sgn\bigl((a-1)(b-1)(a-b)\bigr).
\]
\end{corollary}

The Wilson--Hilferty transformation~\cite{WH} suggests a different choice,
\[
 g(s)=s\left(1-\frac1{9s}\right)^3,\qquad
 \WH(a,b)=\frac{g(a)}{g(a)+g(b)}.
\]
Lyon proved the upper bound when $a=1<b$ and, for each fixed ratio $b/a>1$, for sufficiently large $a$~\cite[Theorems~6 and~8]{Lyon}. The mixed derivative determines how far the threshold $a=1$ can be lowered while retaining the bound for \emph{every} $b>a$.

\begin{theorem}[Wilson--Hilferty bound]\label{thm:wh}
There is a unique $\tau\in(1/9,1)$ such that
\begin{equation}\label{eq:tau}
 L_a(\tau,\tau)=\frac{3}{\tau-1/9}-\frac2\tau .
\end{equation}
For $a>1/9$, the inequality $\Med(a,b)<\WH(a,b)$ holds for every $b>a$ if and only if $a\ge\tau$. In particular it holds for $1\le a<b$, as asserted in Lyon's Conjecture~1.
\end{theorem}

The second part of the paper concerns the expansion of $L$ as both shapes increase. Write $\Delta=1/a-1/b$ and set
\begin{equation}\label{eq:lambda}
 \Linf(a,b)=\log\frac ab-\frac{\Delta}{3}
 -\frac{\Delta(29a^2+50ab+29b^2)}{810ab(a+b)},\qquad R=L-\Linf .
\end{equation}
Lyon~\cite[Theorem~7]{Lyon} proved $R=O(a^{-3})$ for fixed $b/a>1$. His numerical results place the largest values of $a^2R/\Delta$ near $a=b=0.96$, where the quotient itself is undefined.

\begin{theorem}[Uniform remainder and sharp constant]\label{thm:main}
For all $0<a<b$,
\begin{equation}\label{eq:R}
 0<R(a,b)<\kappa\,\frac{\Delta}{a^2},\qquad
 \frac75-2\log 2\le \kappa<\frac1{72}.
\end{equation}
The best possible constant is
\begin{equation}\label{eq:sharp}
 \kappa=\max_{s>0}\Phi(s),\qquad
 \Phi(s)=s^3+\frac{s^2}{3}+\frac{s}{15}-s^4L_a(s,s).
\end{equation}
There is a unique maximiser $s_*$. For $0<a_j<b_j$ write $\Delta_j=1/a_j-1/b_j$. Then
$a_j^2R(a_j,b_j)/\Delta_j\to\kappa$ if and only if $a_j,b_j\to s_*$.
\end{theorem}

In particular, \eqref{eq:R} proves Lyon's Conjecture~2. As Lyon observed, the estimate with $1/72$ also implies Conjecture~1 by his Lemma~5. Theorem~\ref{thm:wh} gives an independent proof and a sharp threshold. In the appendix we obtain
\[
 \tau\simeq0.61612925,\qquad s_*\simeq0.96288787,\qquad
 \kappa\simeq0.0137087092353.
\]
The proofs of the theorems are independent of these numerical evaluations.

\subsection*{Two pairings}
The logit $W=\log(X/(1-X))$ of $X\sim\Beta(a,b)$ has a strictly log-concave density. In Section~\ref{sec:mixed} we pair points using the tangent to its log density at the \emph{median}. A count of zeros gives a directional derivative inequality. An integral formula for the shape derivatives converts it to the sign of $L_{ab}$. Section~\ref{sec:consequences} derives the bounds for the two ratio approximations. For related results on variation of beta quantiles in one shape, see Askitis~\cite{Askitis}.

In Section~\ref{sec:branches} we pair points of equal density on either side of the \emph{mode}. This is related to the inverse branches used for the gamma median by Berg and Pedersen~\cite{BP} and to quadratic changes of variable in asymptotic inversion~\cite{Temme,LyonK}. The two inverse derivatives satisfy a closed differential system. Comparison with its symmetric case controls the error uniformly as $b/a\downarrow1$. Sections~\ref{sec:upper}--\ref{sec:sharp} prove the two signs of the remainder and locate its supremum.

\section{The mixed derivative of the median log odds}\label{sec:mixed}
Write $n=a+b$ and $\sigma(w)=e^w/(1+e^w)$, the inverse of $\logit p=\log(p/(1-p))$. The distribution function $F$ of $W$ and its density $f$ satisfy
\[
 f(w)=\frac{e^{aw}}{\mathrm B(a,b)(1+e^w)^n},\qquad F(L(a,b))=\frac12 .
\]
On compact shape sets, each shape derivative of $f$ decays exponentially in $|w|$, up to a polynomial factor. Thus $F$ is smooth, and so is $L$ by the implicit function theorem since $f(L)>0$. Reflection gives $L(b,a)=-L(a,b)$.

Throughout this section, $a<b$. Abbreviate
\[
 p=\sigma(L),\quad q=1-p,\quad d=a-np,\qquad A=L_a,\quad B=-L_b.
\]
Here, $p$ is the beta median and $d$ is the slope of $\log f$ at $L$.

\begin{lemma}\label{lem:direction}
One has
\begin{equation}\label{eq:direction}
 0<d<\frac{q-p}{3},\qquad qB>pA .
\end{equation}
\end{lemma}
\begin{proof}
First $L<w_0=\log(a/b)$, as in Lyon~\cite[Lemma~8]{Lyon}. In fact the function
$s\mapsto\log[f(w_0+s)/f(w_0-s)]$ has second derivative
$-n[\sigma'(w_0+s)-\sigma'(w_0-s)]<0$ for $s>0$, since $w_0<0$ and $\sigma'$ is even and strictly decreasing on $(0,\infty)$. Its value and first derivative vanish at zero. Thus the mass to the left of $w_0$ exceeds that to the right. In particular $p<a/n<1/2$.

To vary the shapes in the direction $(p,q)$, consider the strictly convex function
\[
 V(w)=\log\frac{1+e^w}{1+e^L}-p(w-L).
\]
It has minimum zero at $L$, and $f(w)/f(L)=\exp(-nV(w)+d(w-L))$.
For $v>0$ let $w_-<L<w_+$ be the preimages of $v$ under $V$. Their separation $s=w_+-w_-$ increases from zero to infinity. Solving $V(w_-)=V(w_+)$ gives
\[
 \sigma(w_-)=\frac{e^{ps}-1}{e^s-1},\qquad
 \sigma(w_+)=\frac{e^s-e^{qs}}{e^s-1}.
\]
The left and right branches contribute densities $f_\pm(v)=f(w_\pm)/|\sigma(w_\pm)-p|$. They each have integral $1/2$. Since $f(w_+)/f(w_-)=e^{ds}$, the difference $f_-(v)-f_+(v)$ has the sign of
\[
 H(s)=qe^s+p-e^{qs}-e^{ds}(pe^s+q-e^{ps}).
\]
This function is negative for large positive $s$, since $d>0$. Direct expansion gives
\[
 H(-s)=-e^{-(1+d)s}H(s),\qquad
 H(s)=\frac{pq}{6}(q-p-3d)s^3+O(s^4).
\]
A nonzero linear combination of at most six exponentials with real exponents has at most five real zeros counted with multiplicity. Combine equal exponents, divide by one exponential, differentiate and apply Rolle's theorem inductively. Here, the equality of masses forces a change of sign at a positive point. That zero, its negative and the zero at the origin already account for five zeros. Hence, the origin has multiplicity exactly three and the signs for $s>0$ are first positive, then negative. The cubic coefficient proves the upper bound for $d$.

Let $v_0$ be the crossing level. Then
\[
 \int_0^\infty v(f_+-f_-)\dd v
 =\int_0^\infty(v-v_0)(f_+-f_-)\dd v>0.
\]
The first moments exist since $V$ grows at most linearly. Vary $(a,b)$ along $(a+\epsilon p,b+\epsilon q)$, holding $p,q$ fixed. The new density is proportional to $f(w)e^{-\epsilon V(w)}$. At fixed $L$ the derivative of its distribution function at $\epsilon=0$ is
\[
 -\int_0^\infty v f_-(v)\dd v+\frac12\int_0^\infty v(f_-+f_+)\dd v>0.
\]
Implicit differentiation of the median therefore gives $pA-qB<0$.
\end{proof}

\subsection{A representation of the shape derivatives}
For $0<x<1$ set
\[
 T_a(x)=\int_0^1\frac{r^{a-1}\dd r}{1-x+xp(1-r)},\qquad
 T_b(x)=\int_0^1\frac{r^{b-1}\dd r}{1-x+xq(1-r)} .
\]
For $i=a,b$ define positive quantities
\[
 H_i=\int_0^1 x^{n-1}(1-x)T_i(x)\dd x,\qquad
 R_i=\frac1{H_i}\int_0^1 x^{n-1}(-\log x)T_i(x)\dd x .
\]
These integrals are finite. Near $x=1$ the functions $T_i$ grow at most logarithmically, as is seen by splitting the integral at $r=1/2$.

\begin{lemma}\label{lem:deriv}
One has
\[
 A=\int_0^1x^{n-1}T_a(x)\dd x,\qquad
 B=\int_0^1x^{n-1}T_b(x)\dd x,
\]
and
\begin{equation}\label{eq:two}
 L_{ab}=H_a(nqB-R_a),\qquad -L_{ab}=H_b(npA-R_b).
\end{equation}
\end{lemma}
\begin{proof}
Write $W_{a,b}$ for $W$. For $\epsilon>0$,
$W_{a,b}\overset{\rm d}=W_{a+\epsilon,b}+\log U$ with an independent
$U\sim\Beta(a,\epsilon)$. To see this, take independent unit-rate gamma variables $G_1,G_2,G_3$ with shapes $a,\epsilon,b$. The sum and ratio change of variables shows that $G_1/(G_1+G_2)$ is independent of $G_1+G_2$. Now write $G_1/G_3$ as the product of this ratio and $(G_1+G_2)/G_3$ and take logarithms.

Writing $F_\epsilon$ for the distribution function at the shifted shapes $(a+\epsilon,b)$ gives
\[
 F(L)-F_\epsilon(L)=\int_0^1 [F_\epsilon(L-\log u)-F_\epsilon(L)]
 \frac{u^{a-1}(1-u)^{\epsilon-1}}{\mathrm B(a,\epsilon)}\dd u .
\]
Divide by $\epsilon$ and let $\epsilon\downarrow0$. Since $\epsilon\mathrm B(a,\epsilon)\to1$ and the difference in brackets is uniformly $O(1-u)$ near $1$, dominated convergence gives
\[
 A f(L)=-\partial_a F(L)
 =\int_0^1 [F(L-\log u)-F(L)]\frac{u^{a-1}}{1-u}\dd u .
\]
Write the bracket as $\int_0^{-\log u} f(L+s)\dd s$, apply Tonelli's theorem and put $u=re^{-s}$. The factor $e^{as}$ from $f(L+s)/f(L)$ cancels, leaving
\begin{equation}\label{eq:derivative}
 A=\int_0^\infty (q+pe^s)^{-n}
 \int_0^1\frac{r^{a-1}}{1-re^{-s}}\dd r\dd s .
\end{equation}
Putting $x=(q+pe^s)^{-1}$ gives the asserted expression for $A$, and reflection gives that for $B$.

Differentiate \eqref{eq:derivative} in $b$ before changing variables. Since $p_b=-pqB$, the logarithmic derivative of the outer factor is
\[
 -\log(q+pe^s)+npqB\frac{e^s-1}{q+pe^s}
 =\log x+nqB(1-x).
\]
The inner integral is $O(1+|\log s|)$ at zero and bounded at infinity. Differentiation adds at most a linear factor to the exponentially decaying tail, locally uniformly in the shapes. We can therefore differentiate under the integral sign. The substitution for $x$ proves the first identity in \eqref{eq:two}. The second follows by interchanging the shapes.
\end{proof}

\newpage
\subsection{A single crossing}
\begin{proof}[Proof of Theorem~\ref{thm:mixed}]
Subtracting the two identities in \eqref{eq:two} after division by $H_a,H_b$ gives
\begin{equation}\label{eq:cross}
 (H_a^{-1}+H_b^{-1})L_{ab}=n(qB-pA)+R_b-R_a .
\end{equation}
Lemma~\ref{lem:direction} handles the first term. To compare $R_a$ and $R_b$, let $\lambda\ge1$. The substitutions $t=q(1-r)$ and $t=p(1-r)$ give
\[
 D_\lambda(x):=qT_b(x)-\lambda pT_a(x)=\int_0^q\frac{G_\lambda(t)}{1-x+xt}\dd t,
\]
where
\[
 G_\lambda(t)=(1-t/q)^{b-1}
 -\lambda\,\mathbf1_{\{t<p\}}(1-t/p)^{a-1}.
\]
The second term is interpreted as zero for $t\ge p$. On $(0,p)$ the ratio of the two powers starts at $1$ and has logarithmic derivative
\[
 \frac{a-1}{p-t}-\frac{b-1}{q-t}
 =\frac{d-(q-p)+(b-a)t}{(p-t)(q-t)} .
\]
The numerator starts negative by \eqref{eq:direction} and increases. Thus the ratio first decreases and can subsequently increase, crossing the level $\lambda$ at most once in $(0,p)$. As $G_\lambda>0$ on $(p,q)$, there is exactly one change of sign from negative to positive, possibly at $p$.

Write $t_0$ for that change of sign. The product $(1-x+xt_0)D_\lambda(x)$ is strictly decreasing, because
\[
 \frac{\partial}{\partial x}\frac{1-x+xt_0}{1-x+xt}
 =\frac{t_0-t}{(1-x+xt)^2}.
\]
Hence $D_\lambda$ can change sign only from positive to negative. In particular,
$\int_0^1 x^{n-1}D_1(x)\dd x=qB-pA>0$ implies $qH_b-pH_a>0$. Indeed the decreasing weight $1-x$ preserves positivity, as one sees by replacing the weight on both sides of a crossing by its value there.

Take $\lambda=qH_b/(pH_a)>1$. Now
$\int_0^1x^{n-1}(1-x)D_\lambda(x)\dd x=0$, so a crossing exists. Multiplication by the strictly decreasing weight $(-\log x)/(1-x)$ makes the integral strictly positive. Thus
\[
 0<qH_bR_b-\lambda pH_aR_a=qH_b(R_b-R_a).
\]
Equation~\eqref{eq:cross} proves the asserted sign of the mixed derivative. Finally, for $z\ge y>x>0$,
\[
 \frac{\partial}{\partial z}\log\frac{m(y,z)}{m(x,z)}
 =\int_x^y L_{ab}(u,z)\dd u>0 .
\]
At $z=y$ the ratio is $1/m(x,y)$. This proves \eqref{eq:triangle}.
\end{proof}

\section{Consequences for ratio approximations}\label{sec:consequences}
\begin{proof}[Proof of Corollary~\ref{thm:edge}]
As in Lyon~\cite[Lemma~6]{Lyon}, define $K(x,y,z)=L(x,y)+L(y,z)-L(x,z)$. This is positive for $x<y<z$ by Theorem~\ref{thm:mixed}. The explicit median for $b=1$ gives
\[
 \logit\edge(a,b)-L(a,b)=L(a,1)+L(1,b)-L(a,b).
\]
For $a<1<b$ the right side is $K(a,1,b)$. For $1<a<b$ and $a<b<1$ it is $-K(1,a,b)$ and $-K(a,b,1)$, respectively. It vanishes on the three equality lines and is antisymmetric in $a,b$. Since the logit is increasing, this gives the stated sign.
\end{proof}

\begin{remark}
The same monotonicity recovers Lyon's gamma-median bound~\cite[Theorem~2]{Lyon}. If $\ga(x)$ is the median of a unit-rate gamma variable of shape $x$, then $z m(x,z)\to\ga(x)$. Indeed the odds have the law of the ratio of independent gamma variables, and the denominator divided by $z$ converges in probability to one. The limiting distribution has a strictly increasing continuous distribution function on $(0,\infty)$, so the medians converge. Comparing the ratio in Theorem~\ref{thm:mixed} at $z=y$ and at infinity gives $m(x,y)>\ga(x)/\ga(y)$.
\end{remark}

\subsection{Reduction to a diagonal slope}
Put $D(s)=L_a(s,s)$, where the derivative is taken before restricting to the diagonal. Theorem~\ref{thm:mixed} gives
\begin{equation}\label{eq:diagint}
 -L(a,b)=\int_a^b L_a(s,b)\dd s>\int_a^b D(s)\dd s,\qquad a<b .
\end{equation}
It follows that any positive differentiable $g$ with $(\log g)'\le D$ on an interval gives an upper bound $g(a)/(g(a)+g(b))$ for the median when $a<b$ belong to that interval. Conversely, if the bound holds for all such pairs, letting $b\downarrow a$ forces $(\log g)'(a)\le D(a)$ at every interior point.

\begin{lemma}\label{lem:slope}
For every $s>0$,
\begin{equation}\label{eq:slope}
 D(s)=\frac12\int_0^\infty w\sech^{2s}(w/2)\dd w
 =\int_0^1(1-y)^{s-1}\frac{\atanh\sqrt y}{\sqrt y}\dd y .
\end{equation}
\end{lemma}
\begin{proof}
At equal shapes, $f$ is symmetric and $L=0$. The derivative of $\log f(w)$ in its first shape is $\log\sigma(w)$ minus its expectation, since the density integrates to one. Splitting the expectation at zero and reflecting yields
\[
 f(0)D(s)=-\partial_a F(0)=\frac12\int_0^\infty
 [\log\sigma(w)-\log\sigma(-w)]f(w)\dd w .
\]
The bracket equals $w$ and $f(w)/f(0)=\sech^{2s}(w/2)$. Substituting $y=\tanh^2(w/2)$ gives the second integral.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:wh}]
For $s>1/9$ the logarithmic derivative of $g(s)=s(1-1/(9s))^3$ is
$3/(s-1/9)-2/s$. Hence $D(s)-(\log g)'(s)$ is the integral against $(1-y)^{s-1}$ of
\[
 Q(y)=\frac{\atanh\sqrt y}{\sqrt y}-3(1-y)^{-1/9}+2 .
\]
The constant term vanishes. For $k\ge1$ the coefficient of $y^k$ is $(1-r_k)/(2k+1)$, where $(u)_k$ denotes the rising factorial and
\[
 r_k=3(2k+1)\frac{(1/9)_k}{k!},\qquad
 r_1=1,\qquad \frac{r_{k+1}}{r_k}-1=\frac{2(k-3)}{9(k+1)(2k+1)} .
\]
Thus the nonzero coefficients begin positive and can change sign only once. Since $Q(y)\to-\infty$ as $y\uparrow1$, a negative coefficient occurs. Divide by $y^j$ for the last positive index $j$. The positive terms now have nonpositive powers and the negative terms have positive powers. The quotient decreases strictly, so $Q$ changes sign exactly once from positive to negative.

If the integral vanishes at $s_0$, the additional weight $(1-y)^{s-s_0}$ makes it strictly positive for $s>s_0$ and strictly negative for $s<s_0$. This follows by subtracting the weight's value at the crossing. As $s\downarrow1/9$ the integral tends to $-\infty$, while at $s=1$ it is $2\log 2-11/8>0$ by \eqref{eq:slope} and $2\log 2=4\atanh(1/3)>4(1/3+1/81)$. Continuity gives the unique zero $\tau$. Equation~\eqref{eq:diagint} proves the bound for $b>a\ge\tau$. If $1/9<a<\tau$, then
\[
 \left.\partial_b\big(\log g(a)-\log g(b)-L(a,b)\big)\right|_{b=a}
 =D(a)-(\log g)'(a)<0,
\]
so the inequality reverses for $b$ sufficiently close to $a$ from above.
\end{proof}

\begin{remark}
Lyon~\cite[discussion of Conjecture~1]{Lyon} estimated the threshold at about $0.615$ and suggested that it might be determined by some $b>1$. In fact, if $a\uparrow\tau$ along pairs violating the bound, then $b\to\tau$ as well. For any fixed $c>\tau$ and every $b\ge c$, \eqref{eq:diagint} gives
\[
 \log\frac{g(a)}{g(b)}-L(a,b)>\int_a^c \bigl(D(s)-(\log g)'(s)\bigr)\dd s
\]
when $1/9<a<\tau$, since the integrand is positive above $\tau$. The right side has a strictly positive limit as $a\uparrow\tau$.
\end{remark}

\section{An equation for the displacement from the mode}\label{sec:branches}
We turn to Theorem~\ref{thm:main}. For $0<a<b$, centre the logit density at its mode, the logit of the beta mean $p_0$. Write
\[
 p_0=\frac{a}{a+b},\quad q_0=1-p_0,\quad t=q_0-p_0,\quad T=t^2,\quad
 h=\frac1a+\frac1b,\quad c=p_0q_0.
\]
Thus $0<t<1$, $\Delta=th$, $1/a=q_0h$ and $1/b=p_0h$. With $w_0=\log(a/b)$ set
\[
 S=\frac{9-T}{270},\quad H=\frac{3+T}{12},\qquad
 Y=\frac13+\frac{27+2T}{810}h=\frac13+\left(S+\frac{T}{162}\right)h .
\]
Then $\Linf=w_0-thY$. Write $L=w_0-thy$ with $y>0$ by Lemma~\ref{lem:direction}. Since $R=\Delta(Y-y)$, the two inequalities in Lyon's Conjecture~2 are equivalent to
\eqn{\label{eq:target} 0<Y-y<\frac{(1+t)^2}{288}\,h^2.}
We shall keep the factor $t$ outside the integrals. This makes it possible to estimate $Y-y$ even as $a$ and $b$ approach one another.

\subsection{Two inverse branches}
The density of $W$ at $w_0+x$, divided by its maximum, is $e^{-\mathcal D(x)/h}$, where
\[
 \mathcal D(x)=\frac{\log(q_0+p_0e^x)-p_0x}{c},\qquad
 \mathcal D'(x)=\frac{e^x-1}{q_0+p_0e^x},\qquad \mathcal D''=1+t\mathcal D'-c(\mathcal D')^2.
\]
For $u>0$, let $x_-(u)<0<x_+(u)$ be the roots of $\mathcal D(x)=u$. They exist uniquely since $\mathcal D$ is strictly convex, has minimum $0$ and tends to infinity in either direction. Define
\[
 z_\pm=x_\pm'=\frac1{\mathcal D'(x_\pm)},\qquad
 Z=\left(\frac{z_+-z_-}{2}\right)^2,\qquad
 \frac{z_++z_-}{2}=-t\left(\frac13+v\right).
\]
The difference of the left and right masses about $w_0$, divided by the maximum density, equals $\int_0^\infty e^{-u/h}(-z_- -z_+)\dd u$. It also equals twice the mass between the median and $w_0$, in the same units. On dividing by $2th$ we obtain
\eqn{\label{eq:median}
 J(y)=M,\quad J(\eta)=\int_0^{\eta}e^{-\mathcal D(-ths)/h}\dd s,\qquad
 M=\frac13+\E v(hE),\quad E\sim\mathrm{Exp}(1).}
Here $E$ is an exponential random variable of mean one. The function $J$ is strictly increasing and $J(y)\le y$. Thus an upper estimate for $M$ and a lower estimate for $J(Y)$ will prove $Y>y$. The reverse estimates will bound $Y-y$ from above.

\subsection{The differential system}
Since $z_\pm$ is the reciprocal of $\mathcal D'$ along its branch, its derivative in $u$ is $-\mathcal D''(x_\pm)z_\pm^3$. Thus each $z=z_\pm$ satisfies $z'=-z^3-tz^2+cz$. With $m_0=-t(1/3+v)$ and $\omega=\sqrt Z$ we have $z_\pm=m_0\pm\omega$. In the equation for $\omega'$ the coefficient of $\omega$ is $c-2tm_0-3m_0^2=H-3Tv^2$. The mean and difference equations therefore yield
\begin{equation}\label{eq:ode}
 \boxed{\begin{aligned}
 Z'&=2Z(H-3Tv^2-Z),\\
 v'&=\tfrac52 S+(H-3Z)v-Tv^3 .
 \end{aligned}}
\end{equation}
At the origin $\mathcal D(x)=x^2/2+tx^3/6+O(x^4)$. Inverting in $\sqrt{2u}$ gives $x_\pm=\pm\sqrt{2u}-tu/3+O(u^{3/2})$, whence $Z=1/(2u)+O(1)$ and $v\to0$. These expansions may be differentiated because $x\sqrt{2\mathcal D(x)/x^2}$ is analytic near zero with derivative $1$.

\subsection{Bounds for the two branches}
\begin{lemma}\label{lem:branches}
For $u>0$ one has
\eqn{\label{eq:basic} 0<v(u)<\frac16,\qquad Z(u)>\frac14,\qquad v(u)\le Su.}
\noindent Moreover,
\begin{equation}\label{eq:zbound}
 \frac1{2u}+\frac H2\le Z(u)\le P_H(u),
 \qquad P_k(u)=\frac{k}{1-e^{-2ku}}\quad(k>0).
\end{equation}
\end{lemma}
\begin{proof}
Near zero the equation $v'+(3Z-H+Tv^2)v=5S/2$ has integrating factor asymptotic to a positive multiple of $u^{3/2}$, since $Z=1/(2u)+O(1)$. Hence $v\sim Su$. On the boundaries $v=0$ and $v=1/6$, the values of $v'$ are $5S/2$ and $1/8-Z/2$. On $Z=1/4$ one has $Z'\ge0$ for $0\le v\le1/6$, strictly so below $1/6$ since $T>0$. The corner $(Z,v)=(1/4,1/6)$ is an equilibrium and cannot be reached in finite time by uniqueness. This proves the first two inequalities by a first exit argument.

The equation
\[
 (1/Z)'=2-2(H-3Tv^2)(1/Z),\qquad (1/Z)(0+)=0
\]
gives $P_k(u)\le Z(u)\le P_H(u)$ whenever $H-3Tv(s)^2\ge k$ on $0<s\le u$, by comparison with the constant coefficients. In fact, writing $k(s)=H-3Tv(s)^2$ gives
\[
 1/Z(u)=2\int_0^u\exp\left(-2\int_r^u k(s)\dd s\right)\dd r .
\] In particular $k=1/4$ is allowed. Since
\eqn{\label{eq:coth}
 P_k(u)=\frac1{2u}+\frac k2+\frac k2\left(\coth(ku)-\frac1{ku}\right),}
we have $Z\ge1/(2u)+1/8$. Thus $v'+3v/(2u)\le5S/2$ because $H\le1/3$. Multiplication by $u^{3/2}$ and integration prove $v\le Su$.

We claim $Z\ge 1/(2u)+H/2$. For $u\ge6$ this follows from $Z>1/4$. For $0<u\le6$ use
\[
 k=H-3T\min\{S^2u^2,1/36\}\ge1/4,\qquad
 (H-k)/2\le TSu/4\le u/120 .
\]
For the bound on $(H-k)/2$ use $\min\{S^2u^2,1/36\}\le Su/6$. The function $\coth x-1/x$ increases for $x>0$ since $\sinh x>x$, and for $0<x\le3/2$ it is at least $x/3-x^3/45\ge4x/15$. Indeed, in
$(45x)\cosh x-(45+15x^2-x^4)\sinh x$ the coefficient of $x^j/j!$ for odd $j\ge1$ is $(j-1)(j-3)(j-5)(j+3)$. It vanishes through degree five and is positive thereafter. Since $ku\ge u/4$ and $u/4\le3/2$, the last term of \eqref{eq:coth} is at least $(1/8)(4/15)(u/4)=u/120$, proving the claim.

\end{proof}

\begin{lemma}\label{lem:Mupper}
For $\delta=H/7$,
\begin{equation}\label{eq:Mupper}
 M\le M_0:=\frac13+Sh\frac{1+\delta h}{1+3\delta h},\qquad M<\frac12 .
\end{equation}
\end{lemma}
\begin{proof}
By \eqref{eq:zbound}, $v'+(3/(2u)+H/2)v\le5S/2$. Substituting $S u/(1+\delta u)$ into the left side gives $5S/2+S(\delta u)^2/(1+\delta u)^2$, so comparison gives $v\le S u/(1+\delta u)$. For $U=hE$, Cauchy--Schwarz yields
\[
 \E\frac{U^2}{1+\delta U}\ \ge\
 \frac{(\E U^2)^2}{\E[U^2(1+\delta U)]}=\frac{2h^2}{1+3\delta h}.
\]
Writing $U/(1+\delta U)=U-\delta U^2/(1+\delta U)$, we obtain the first bound. The second follows from $v<1/6$.
\end{proof}

\section{The upper bound by comparison with the symmetric case}\label{sec:upper}
For an upper bound on $Y-y$ we need a lower bound on $M$, since $y\ge M$. Compare \eqref{eq:ode} with its symmetric version $T=0$. In that version $Z_0=P_{1/4}$ and
\[
 v_0'=\frac1{12}+\left(\frac14-3Z_0\right)v_0,\qquad v_0(0+)=0 .
\]
We construct this bounded solution explicitly below. Since $0\le\partial_k P_k(u)\le1$ (use $1-2ku\le e^{-2ku}$ and $1+2ku\le e^{2ku}$), Lemma~\ref{lem:branches} and $Z\ge P_{1/4}$ give
$0\le Z-Z_0\le H-1/4=T/12$. Put $w=(1-T/9)v_0-v$. Subtracting the differential equations yields
\[
 w'+(3Z_0-1/4)w=\bigl[3(Z-Z_0)-T/12+Tv^2\bigr]v .
\]
The right side has absolute value at most $(7T/36)(u/30)$ by \eqref{eq:basic}. Since $3Z_0-1/4\ge3/(2u)$, the integrating factor formula gives
\eqn{\label{eq:w}
 |w(u)|\le \int_0^u (s/u)^{3/2}\frac{7Ts}{1080}\dd s
 =\frac{Tu^2}{540}.}

\subsection{The diagonal estimate}
\begin{lemma}\label{lem:diag}
For every $h>0$,
\eqn{\label{eq:diag}
 \E v_0(hE)>\frac h{30}-\frac{h^2}{288}.}
\end{lemma}
\begin{proof}
Set $r=1-e^{-u/2}$ and $K(r)=1/3+v_0(u)$. The equation for $v_0$ becomes
$2r(1-r)K'=1+(r-3)K$. Matching coefficients gives
\[
 K(r)=\sum_{j=0}^\infty\frac{r^j}{(2j+1)(2j+3)} .
\]
The series converges at $1$ and satisfies the differential equation on $(0,1)$. The initial value is $1/3$ and uniqueness among bounded solutions follows by the integrating factor. Set $P_j^*=\E(1-e^{-hE/2})^j$. The substitution $r=1-e^{-u/2}$ in the exponential integral, or the beta integral, gives
\[
 P_0^*=1,\qquad P_{j+1}^*=\frac{(j+1)h}{(j+1)h+2}\,P_j^*,
 \qquad \E v_0(hE)=\sum_{j\ge1}\frac{P_j^*}{(2j+1)(2j+3)} .
\]
Keeping only a fixed number of terms would lose accuracy for moderate $h$. We bound the entire tail from $j=3$ by telescoping. Put $D_j=4(h+1)j+3h+6$ and
\[
 b_j=\frac{(4j+3)h^2+(4j+8)h+8}{2(h+2)(2j+1)D_j}.
\]
Direct subtraction gives
\[
 \frac1{(2j+1)(2j+3)}-b_j
 +\frac{(j+1)h}{(j+1)h+2}b_{j+1}
 =\frac{3h(h+4)}{(2j+3)((j+1)h+2)D_j D_{j+1}}>0 .
\]
Multiply by $P_j^*$ and sum. Since $b_jP_j^*\to0$, the expectation exceeds $P_1^*/15+P_2^*/35+b_3P_3^*$.

Subtracting $h/30-h^2/288$ from this last expression gives
\[
 \frac{h^2 Q(h)}{10080(h+1)(h+2)^2(3h+2)(5h+6)},
\]
where
\[
 Q(h)=525h^5-1435h^4+112h^3+808h^2+1712h+528 .
\]
To see positivity, the coefficients in ascending order of the two polynomials
$Q(2+x)$ and $(1+x)^5 Q(2/(1+x))$ are respectively
\[
 (1920,2368,9040,9632,3815,525),\qquad
 (1920,4864,36416,22208,6064,528).
\]
Taking $x\ge0$ covers both sides of $h=2$ and proves \eqref{eq:diag}.
\end{proof}

\subsection{Recovering the displacement from the mass}
The estimate $y\ge M$ loses a term of order $Th$. To recover it, put $F(s)=\mathcal D(-ths)/h$ and $r(x)=-\mathcal D'(-x)$ for $s,x\ge0$. Then
\[
 x-x^2/2\le1-e^{-x}\le r(x)=\frac{1-e^{-x}}{q_0+p_0e^{-x}}\le x ,
\]
where the final inequality follows from $r'=1-tr-cr^2\le1$ and $r(0)=0$. Integrate $F'(s)=t r(ths)$ and use $1-e^{-F}\ge F-F^2/2$ to get
\[
 1-e^{-F(s)}\ge\frac{Ths^2}{2}-\frac{t^3h^2s^3}{6}-\frac{T^2h^2s^4}{8} .
\]
Since $y\ge M\ge1/3$ and $1-e^{-F}\ge0$, integrating the lower bound only to $1/3$ gives
\[
 y-M=\int_0^y(1-e^{-F(s)})\dd s
 \ge\frac{Th}{162}-h^2\left(\frac{t^3}{1944}+\frac{T^2}{9720}\right)
 \ge\frac{Th}{162}-\frac{Th^2}{1620}.
\]
Put $C(h)=(h/30-\E v_0(hE))/h^2$. Subtracting the last estimate from $Y-M$ and using \eqref{eq:w} with $\E[(hE)^2]=2h^2$ yields
\eqn{\label{eq:improved}
 \frac{Y-y}{h^2}\le (1-T/9)C(h)+\frac{7T}{1620}
 <\frac{(1+t)^2}{288}.}
Here $7/1620=1/270+1/1620$. For the strict inequality use $C(h)<1/288$ from \eqref{eq:diag} and $7T/1620\le 7t/1620<2t/288$. This proves the upper half of \eqref{eq:target}.

\section{Positivity of the remainder}\label{sec:positive}
To show $Y>y$ we prove $J(Y)>M$. Since $F'(s)\le t/q_0\le1$, we have $J(Y)\ge1-e^{-Y}$. This suffices for $h\ge11$, when $Y\ge7/10>\log 2$ and $M<1/2$.

For $0<h\le11$, integrating $r'+tr\le1$ gives $tr(x)\le1-e^{-tx}$, so $F'(s)=t r(ths)\le1-e^{-Ths}$. Integrating twice, with $z=ThY$, yields
\[
 \frac1Y\int_0^Y F(s)\dd s\le
 Y\left(\frac12-\frac1z+\frac{1-e^{-z}}{z^2}\right)
 \le \frac{Yz}{6+3z/2}=:U .
\]
For the second inequality, clearing positive factors reduces it to
\[
 e^z(z^3-6z^2+18z-24)+24+6z\ge0 .
\]
The constant and linear terms vanish and the coefficient of $z^j/j!$ for $j\ge2$ is $(j-2)(j-3)(j-4)$. Jensen's inequality and $e^{-U}\ge(2-U)/(2+U)$ give
\eqn{\label{eq:J}
 J(Y)\ge Y e^{-U}\ge J_0:=Y\frac{2-U}{2+U}.}
For $0\le U<2$ the exponential inequality follows from $2\atanh(U/2)\ge U$. For $U\ge2$ the rational lower bound is nonpositive.

It remains to compare $J_0$ with the smaller of the two upper bounds on $M$. Writing $K=12+ThY(3+Y)$, we have
\begin{equation}\label{eq:J0}
 J_0=Y-\frac{2ThY^3}{K}.
\end{equation}
We split at $h=9$ because $M_0=1/2$ there when $T=1$.

\subsection{The range \texorpdfstring{$9\le h\le11$}{9 to 11}}
On this range $19/30\le Y<1$. It follows from \eqref{eq:J0} that
\[
 \frac K h(J_0-1/2)=\frac{12}{h}(Y-1/2)-TY(1-Y)(3/2-Y).
\]
The first term is at least $8/45+4T/135$. Both $Y(1-Y)$ and $3/2-Y$ decrease on $[19/30,1]$, so the subtracted term is at most $2717T/13500$. The resulting affine lower bound is positive at both $T=0$ and $T=1$. Thus $J(Y)>1/2>M$.

\subsection{The range \texorpdfstring{$0<h\le9$}{0 to 9}}
Let $x=h/9$ and set
\[
 b_0=\frac{27+2T}{90},\qquad u_0=\frac{9(3+T)}{28},\qquad
 v_*=\frac{(3+T)(9-T)}{1260}.
\]
Then $Y=1/3+b_0x$, $3\delta h=u_0x$ and $18\delta S=v_*$. Using $Y-M_0=Th/162+2\delta Sh^2/(1+3\delta h)$, form
\[
 P=\frac{(1+u_0x)K}{9x^2}(J_0-M_0)
 =v_*K-T(1+u_0x)\frac{2Y^3-K/162}{x}.
\]
The last quotient is a polynomial since $K=12+10Tx+33Tb_0x^2+9Tb_0^2x^3$. Collecting powers of $T$ gives
\begin{align*}
 P={}&\frac9{35}
 -T\left(\frac17+\frac{111x}{700}+\frac{27x^2}{1750}+\frac{243x^3}{7000}\right)\\
 &+T^2\left(\frac{106}{2835}+\frac{397x}{6300}
          +x^2\left(\frac{437}{14000}-\frac{99x}{5600}\right)\right)\\
 &+T^3x\left(\frac{1817}{170100}+\frac{3769x}{378000}-\frac{199x^2}{84000}\right)\\
 &+T^4x^2\left(\frac{409}{729000}-\frac{11x}{94500}-\frac{Tx}{567000}\right).
\end{align*}
The last two lines are nonnegative for $0\le x,T\le1$, as is the term in $T^2x^2$ in the second line. In the negative term use $x^3,x^2\le x$. This gives the affine lower bound
\[
 P\ge\frac9{35}-\frac T7+\frac{106T^2}{2835}
 +x\left(-\frac{1461T}{7000}+\frac{397T^2}{6300}\right).
\]
The coefficient of $x$ is nonpositive. Substituting $x=1$ gives
\[
 P\ge\frac9{35}-\frac{2461T}{7000}+\frac{5693T^2}{56700}
 \ge\frac{3389}{567000}>0,
\]
since the quadratic decreases on $[0,1]$. Thus $J(Y)\ge J_0>M_0\ge M$. Combining all three ranges proves $Y>y$, hence $R>0$. Together with \eqref{eq:improved} this settles Conjecture~2.

\section{The optimal constant}\label{sec:sharp}
The estimate \eqref{eq:improved} distinguishes the contribution from the symmetric case and an error proportional to $T$. This allows the full extremal problem to be reduced to one variable.

\subsection{The limiting error on the diagonal}
Recall that $C(h)=(h/30-\E v_0(hE))/h^2$. Fix $h$ and let $t\downarrow0$. By \eqref{eq:w}, $M\to1/3+\E v_0(hE)$. Furthermore,
\[
 0\le y-M\le \int_0^y F(s)\dd s\le \frac{ThY^3}{6}
\]
because $y<Y$ and $F(s)\le Ths^2/2$. It follows that
\begin{equation}\label{eq:lim}
 \frac{a^2R(a,b)}{\Delta}=\frac4{(1+t)^2}\frac{Y-y}{h^2}
 \longrightarrow 4C(h).
\end{equation}
All these estimates are uniform on compact $h$-intervals in $(0,\infty)$.

To identify the limit directly, write $s=2/h$, so that $a=s/(1+t)$ and $b=s/(1-t)$. At $t=0$, the derivatives of $\log(a/b)$ and $L(a,b)$ with respect to $t$ are $-2$ and $-2sD(s)$, respectively. Thus
\[
 y=\frac{\log(a/b)-L(a,b)}{th}\longrightarrow s^2D(s)-s,
 \qquad 4C(2/s)=s^3+\frac{s^2}3+\frac{s}{15}-s^4D(s)=\Phi(s).
\]

\subsection{Existence and uniqueness of the maximum}
The expansion for $K(r)$ in Lemma~\ref{lem:diag} gives
$v_0(u)=u/30-u^2/840+O(u^3)$ at zero. Since $v_0$ is bounded, the error is bounded by a constant times $u^3$ on the full positive axis. Consequently $C(0+)=1/420$ and $C(\infty)=0$. On the other hand, $D(1)=2\log2$, so
\[
 C(2)=\frac14(7/5-2\log2)>\frac1{360}.
\]
Indeed $\log2=2\atanh(1/3)<25/36$ by replacing every denominator after the first in the power series by $3$. Continuity gives a maximum in the interior, and Lemma~\ref{lem:diag} places it strictly below $1/288$.

\begin{lemma}\label{lem:unique}
The function $C$ has exactly one critical point in $(0,\infty)$. It increases strictly before that point and decreases strictly afterwards.
\end{lemma}
\begin{proof}
We first show that $v_0'''$ changes sign exactly once. In the coordinate $r=1-e^{-u/2}$ the operator $\mathrm d/\mathrm d u$ is $(1-r)\partial_r/2$. Applying it twice to the series of Lemma~\ref{lem:diag} gives
\[
 v_0''(u)=\sum_{j\ge0}c_j r^j,\qquad
 c_j=\frac{4j^2-12j-1}{4(2j+1)(2j+3)(2j+5)(2j+7)} .
\]
For example, one differentiation sends a coefficient sequence $(a_j)$ to $((j+1)a_{j+1}-ja_j)/2$. After the first differentiation the coefficients are
$-(2j-1)/(2(2j+1)(2j+3)(2j+5))$. They are $O((j+1)^{-2})$, so summing the coefficients of the second derivative telescopically gives $\sum c_j=0$. Hence $v_0''(u)\to0$ as $u\to\infty$, while $v_0''(0)=-1/420$.

Now $c_1,c_2,c_3<0$ and $c_j>0$ for $j\ge4$. Dividing
$\sum_{j\ge1}jc_jr^{j-1}$ by $r^2$ produces a strictly increasing function on $(0,1)$. It begins negative and must become positive, since $v_0''$ tends to zero from an initial negative value. Thus $v_0'''$ changes sign once, from negative to positive. Moreover it is bounded, because $j|c_j|$ is bounded and the derivative series is multiplied by $(1-r)/2$.

Integration by parts twice, using $v_0(0)=0$ and $v_0'(0)=1/30$, gives
\begin{equation}\label{eq:laplace}
 C(h)=-\int_0^\infty e^{-x}v_0''(hx)\dd x,\qquad
 h^2 C'(h)=-\int_0^\infty u e^{-u/h}v_0'''(u)\dd u .
\end{equation}
The differentiated series above give bounded derivatives through order three, justifying the integrations and differentiation. If $C'(h_*)=0$, changing $h_*$ to $h>h_*$ multiplies the last integrand by the strictly increasing factor $e^{u(1/h_*-1/h)}$. Subtract its value at the zero of $v_0'''$ to see that $C'(h)<0$. For $h<h_*$ the weight is decreasing and $C'(h)>0$. An interior maximiser exists, so this proves the lemma.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
Let $C_*=\max_{h>0} C(h)$ and $s_*=2/h_*$, where $h_*$ is the unique maximiser. By \eqref{eq:improved},
\[
 \frac{a^2R}{\Delta}\le\frac4{(1+t)^2}
 \left[(1-T/9)C(h)+\frac{7T}{1620}\right]<4C_* .
\]
For the last inequality use $(1+t)^2-(1-T/9)\ge28T/9$ and $C_*>1/360$. In particular the gap from $4C_*$ is bounded below by a positive constant times $T$. Thus any maximising sequence must have $t\to0$, and the same inequality then forces $C(h)\to C_*$. The limits at zero and infinity and Lemma~\ref{lem:unique} imply $h\to h_*$. Equivalently $a,b\to s_*$. Conversely, \eqref{eq:lim} gives convergence to $4C_*$ for every such sequence. This proves \eqref{eq:sharp} with $\kappa=4C_*$, and the stated bounds follow from $C(2)\le C_*<1/288$.
\end{proof}

\appendix
\section{Numerical values from rational sums}\label{sec:appendix}
We give finite checks for the following enclosures. They are separate from the proofs of Theorems~\ref{thm:wh} and~\ref{thm:main}.
\begin{equation}\label{eq:digits}
\begin{aligned}
 0.61612925&<\tau<0.61612926,\\
 0.962887873&<s_*<0.962887874,\\
 0.0137087092353084&<\kappa<0.0137087092353086 .
\end{aligned}
\end{equation}
In the first integral of \eqref{eq:slope} use
\[
 \sech^{2s}(w/2)=e^{-sw}\left(1-\frac{1-e^{-w}}2\right)^{-2s}.
\]
Expand the last factor by the binomial series. The terms are nonnegative and, by differentiating $\mathrm B(s,j+1)$ in $s$,
\[
 \int_0^\infty w e^{-sw}(1-e^{-w})^j\dd w
 =\mathrm B(s,j+1)\sum_{k=0}^j\frac1{s+k}.
\]
Put
\[
 \begin{gathered}
 z_0=\frac1s,\qquad z_{j+1}=z_j\frac{2s+j}{2(s+j+1)},\\
 H_j=\sum_{k=0}^j\frac1{s+k},\qquad H_j^{(2)}=\sum_{k=0}^j\frac1{(s+k)^2},
 \qquad G_j=\sum_{k=0}^{j-1}\frac2{2s+k}.
 \end{gathered}
\]
Then $z_j=(2s)_j\mathrm B(s,j+1)/(2^j j!)$, so its logarithmic derivative is $G_j-H_j$. Consequently
\begin{equation}\label{eq:series}
 D(s)=\frac12\sum_{j\ge0} z_j H_j,\qquad
 D'(s)=\frac12\sum_{j\ge0} z_j\big[(G_j-H_j)H_j-H_j^{(2)}\big].
\end{equation}
For $1/2\le s\le1$ we have $z_j\le2^{1-j}$, $H_j,G_j\le2(j+1)$ and $H_j^{(2)}\le4(j+1)$. Thus both series are dominated termwise by $12(j+1)^2 2^{-j}$, which also justifies differentiation. From $j=96$ onwards the ratio of successive majorants is below $3/5$, so the omitted tails after $j=95$ are bounded by $30\cdot97^2\,2^{-96}<4\cdot10^{-24}$.

For reproducibility the following table gives rational comparisons using \eqref{eq:series} with $0\le j<96$. A subscript $96$ denotes substitution of the truncated sums in
\[
 W(s)=D(s)-\frac3{s-1/9}+\frac2s,\quad
 \Phi'(s)=3s^2+\frac{2s}3+\frac1{15}-4s^3D(s)-s^4D'(s)
\]
and in \eqref{eq:sharp}. Each decimal endpoint in the table is a rational number.
\begin{center}\small
\begin{tabular}{@{}llrr@{}}
\toprule
$s$ & Quantity & Lower bound & Upper bound\\
\midrule
$0.61612925$&$10^{10}W_{96}(s)$&$-8.54$&$-8.53$\\
$0.61612926$&$10^{10}W_{96}(s)$&$10.82$&$10.83$\\
$0.962887873$&$10^{12}\Phi'_{96}(s)$&$2.03$&$2.04$\\
$0.962887874$&$10^{12}\Phi'_{96}(s)$&$-2.66$&$-2.65$\\
$0.962887873$&$\Phi_{96}(s)$&$0.01370870923530846$&$0.01370870923530848$\\
\bottomrule
\end{tabular}
\end{center}
The tail bounds preserve the four signs. The uniqueness results give the first two enclosures in \eqref{eq:digits}. To obtain the last one, note that for $0.9\le s\le1$ and $j=0,1,2$,
\[
 |D^{(j)}(s)|\le2\int_0^\infty w^{j+1} e^{-0.9w}\dd w
 =\frac{2(j+1)!}{0.9^{j+2}},
\]
by \eqref{eq:slope}, since $2\log\cosh(w/2)\le w$. In particular
\[
 |\Phi''(s)|\le 6+2/3+12|D(s)|+8|D'(s)|+|D''(s)|<100.
\]
Taylor's theorem about the stationary point $s_*$ bounds the difference between $\kappa$ and $\Phi(0.962887873)$ by $50\cdot10^{-18}$. The last row now gives the stated interval.

\section*{Use of artificial intelligence}
Initially, the author used Neon and Opus in an attempt to solve the problem by setting up a ``proof council'' between them, but the models did not prove to be powerful enough. Subsequently, the author turned to OpenAI's ChatGPT (Astra 6.3 Pro), which developed the proofs in approximately 15 minutes, and drafted the manuscript. It also generated and ran symbolic and rational arithmetic checks of the identities and numerical comparisons. The arguments and finite comparisons are given in the text.

\end{document}